\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={F-positivity for two-foot posets},pdfauthor={Robert Barritz},
  pdfsubject={P-partitions, fundamental positivity, and support containment},
  bookmarksnumbered=true}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\suppF}{\operatorname{supp}_{F}}
\newcommand{\Des}{\operatorname{Des}}
\newcommand{\LE}{\mathcal L}
\newcommand{\Dpos}[3]{D_k(#1,#2,#3)}
\newcommand{\Upos}[3]{U_k(#1,#2,#3)}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries F-positivity for two-foot posets\par}
\vspace{10pt}
{\normalsize Robert Barritz\par}
\vspace{3pt}
{\small Prepared with substantive AI assistance\par}
\vspace{7pt}
{\small Preprint \textperiodcentered{} Version 2
  \textperiodcentered{} 29 November 2026\par}
\end{center}
\vspace{2pt}

\begin{abstract}
We characterize fundamental positivity among naturally labeled posets formed
from a longest chain by adding one element attached on both sides and one
element attached on one side. A short condition on the attachment endpoints
is equivalent both to fundamental positivity and to containment of fundamental
supports. Necessity is detected by two-descent support, encoded by a product
of two interval sums. Sufficiency follows from relation deletion and a direct
descent-preserving injection for an endpoint swap. The injection has an explicit
rectangular complement, and every nontrivial swap gives a comparison beyond
relation deletion under any vertex bijection. This treats a restricted
interacting case of the Type-B-foot extension proposed by
Lesnevich and McNamara. We also formulate a window-count conjecture for
arbitrary numbers of feet at a fixed spine length; the classification proved
here is its two-foot instance.
\end{abstract}

\noindent\textbf{Assurance status.}
\textbf{All proved results in this paper are formalized and verified in Lean.}
The proofs cover the two-foot classification, the descent
formula, the swap identity (including Example~\ref{ex:small}), and the obstruction to relation deletion. The swap identity and the obstruction assume $b<j$ in addition to endpoint admissibility. The verification includes the passage from
linear extensions to the generating functions used here. It trusts Lean and
its pinned libraries. The cited results of Lesnevich and McNamara
are used as background and lie outside the formal proofs. No human mathematical examination is recorded.
Conjecture~\ref{conj:window} remains open in this paper and its formalization.

\section{The family and the classification}

For a finite naturally labeled poset $P$, let $K_P$ be its $P$-partition
generating function. We write $P\leq_F Q$ when $K_Q-K_P$ has nonnegative
coefficients in the fundamental quasisymmetric basis. In degree $n$,
$\suppF(K)$ consists of the sets $S$ for which $F_{n,S}$ has a nonzero
coefficient in $K$. A basic sufficient
condition is relation deletion: weakening the order enlarges the set of
linear extensions under a common natural labeling. The converse need not hold.
Our purpose is to describe exactly the additional comparisons needed in one
small infinite family.

Fix an integer $k\geq3$ and a chain
\[
  c_1<c_2<\cdots<c_k.
\]
The poset $\Dpos abj$ is generated by this chain and two further elements
$z,y$, with generating relations
\begin{equation}\label{eq:lower-def}
 c_a<z<c_b,\qquad y<c_j,
 \qquad 1\leq a,\quad a+2\leq b\leq k,\quad 2\leq j\leq k.
\end{equation}
All other relations are precisely their transitive consequences.
The poset $\Upos abj$ instead has $c_j<y$, with $1\leq j\leq k-1$;
the conditions on $a,b$ are unchanged. A triple $(a,b,j)$ is
\emph{admissible} for its orientation when it satisfies these inequalities.
Throughout, $K_P$ counts weakly order-preserving maps. We call $c_1,\ldots,c_k$ the \emph{spine}, $z$ the
\emph{two-sided foot}, and $y$ the \emph{lower} or \emph{upper foot}.
The feet need not be incomparable: for instance, $y<z$ in
\eqref{eq:lower-def} when $j\leq a$.

The spine is longest. In the lower case, a chain using $z$ omits all the
$b-a-1\geq1$ spine elements strictly between $c_a$ and $c_b$; a chain using
$y$ omits the first $j-1\geq1$ spine elements. If it uses both feet, then
$y<z$ forces $j\leq a$, so these omissions are disjoint. It therefore has
at most $k$ elements. The upper case follows by duality. In particular, all
members have $n=k+2$ elements, and the two-sided foot creates a cycle in the
undirected Hasse diagram.

Lesnevich--McNamara characterize positivity for a spine with one foot and for
caterpillar posets with one-sided or isolated feet
\cite[Theorems 6.1 and 6.2]{LM}; the latter statement must be read in its
corrected form \cite{LMcorrection}. Their Section~7(3) proposes allowing
two-sided, or Type~B, feet (Type~III in the earlier arXiv versions) in the
caterpillar family. The present result
handles exactly one such foot together with one lower or upper foot.

\begin{theorem}\label{thm:classification}
Fix $k\geq3$, and assume every displayed parameter triple is admissible.
For $P=\Dpos abj$ and $Q=\Dpos ABJ$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\suppF(K_P)\subseteq\suppF(K_Q)$;
\item $P\leq_F Q$;
\item The endpoints satisfy
\begin{equation}\label{eq:lower-criterion}
 A\leq a,\qquad B\geq b,\qquad
 \bigl[J\geq j\ \text{or}\ (J\geq b\ \text{and}\ B\geq j)\bigr].
\end{equation}
\end{enumerate}
For $P=\Upos abj$ and $Q=\Upos ABJ$, the same equivalence holds with
\begin{equation}\label{eq:upper-criterion}
 A\leq a,\qquad B\geq b,\qquad
 \bigl[J\leq j\ \text{or}\ (J\leq a\ \text{and}\ A\leq j)\bigr]
\end{equation}
in place of \eqref{eq:lower-criterion}.
No lower-foot member and upper-foot member have comparable fundamental
supports in either direction.
\end{theorem}

Under $B\geq b$, the disjunction in \eqref{eq:lower-criterion} is equivalently
\begin{equation}\label{eq:sorted}
 \min(B,J)\geq\min(b,j),\qquad
 \max(B,J)\geq\max(b,j).
\end{equation}
Indeed, the case $J\geq j$ satisfies both inequalities. If $J<j$, the first
inequality rules out $b\geq j$ and then forces $J\geq b$; the second
forces $B\geq j$. Conversely, if $b\leq J<j\leq B$, the target
minimum and maximum are $J$ and $B$, and the source minimum and maximum
are $b$ and $j$.

The proof has two parts. Two-descent support forces the endpoint conditions.
A uniform endpoint swap, proved by a direct injection, then supplements
relation deletion to give sufficiency. The injection needs a separate construction when the two-sided foot occupies its first possible gap, $t=a$.

Some of these necessities are already supplied by known jump conditions.
In the all-strict labeling, the longest downward chain lengths, in edges,
form the multiset $\{0,\ldots,k-1\}\mathbin{\uplus}\{0,a\}$; the upward
lengths form $\{0,\ldots,k-1\}\mathbin{\uplus}\{k-j+1,k-b+1\}$.
The bar and dual versions of \cite[Corollary 3.5]{LM} compare the
cumulative jump counts at every threshold. Cancelling the common spine
contribution gives $A\leq a$ from the downward lengths. For the upward
lengths, the two extra jumps are $k+1$ minus the two upper endpoints.
Comparing the ordered jumps therefore gives \eqref{eq:sorted}. We do not claim these marginal invariants
as new. The classification also retains which foot carries the endpoint
$b$, through $B\geq b$, and explains the crossing-endpoint comparisons.

Cell-transfer inequalities for products
of $P$-partition enumerators provide related positivity results
\cite{LP}; our claim is the stated pairwise classification, not a general
replacement for cell transfer or poset assembly.

\section{Two-descent support}

For clarity, if $S\subseteq[n-1]$, we use
\[
 F_{n,S}=\sum_{\substack{i_1\leq\cdots\leq i_n\\
                         r\in S\Rightarrow i_r<i_{r+1}}}
 x_{i_1}\cdots x_{i_n}.
\]
The function $K_P$ enumerates order-preserving maps
$f:P\to\mathbb Z_{>0}$ by the monomial $\prod_{v\in P}x_{f(v)}$.
It therefore depends only on the underlying poset when all relations are weak.
For any natural labeling $\omega$, the Gessel--Stanley expansion is
\begin{equation}\label{eq:LE-expansion}
 K_P=\sum_{\pi\in\LE(P)}F_{n,\Des_\omega(\pi)};
\end{equation}
see \cite[Theorem 2.5]{LM} and the original references there.
Here $\Des_\omega(\pi)$ consists of the positions at which the word of
$\omega$-labels decreases. In particular, $\suppF(K_P)$ is the collection
of descent sets occurring in \eqref{eq:LE-expansion}.

For the lower-foot family choose the natural label order
\begin{equation}\label{eq:label-order}
 y,\ c_1,\ldots,c_a,\ z,\ c_{a+1},\ldots,c_k.
\end{equation}
Number spine gaps by $0,\ldots,k$, so gap $i$ follows the first $i$ spine
elements. Every extension places $z$ in a gap $t\in[a,b-1]$ and $y$ in a
gap $s\in[0,j-1]$. If $s=t$, then $a\leq t=s<j$. The generators give no path from $y$ to $z$ when $j>a$, and no path from $z$ to $y$, so either foot order is allowed. These conditions
are sufficient because they respect the generating relations, hence all
transitive consequences, and necessary because every extension respects those
relations. This remains valid when the feet are transitively comparable.

\begin{lemma}\label{lem:kernel}
Under the natural labeling \eqref{eq:label-order}, every extension of
$\Dpos abj$ has at most two descents. Its two-descent
coefficients are given by the polynomial
\begin{equation}\label{eq:kernel}
 T_{a,b,j}(x)=
 (x_1+\cdots+x_{j-1})(x_{a+1}+\cdots+x_{b-1}).
\end{equation}
For $1\leq u\leq v\leq k$, the coefficient of
$F_{k+2,\{u,v+1\}}$ in $K_{\Dpos abj}$ equals the coefficient of $x_u x_v$
in $T_{a,b,j}$. Every two-element subset of $[k+1]$ occurs as
$\{u,v+1\}$ for exactly one such pair.
\end{lemma}

\begin{proof}
Under \eqref{eq:label-order}, the smaller, right-hand letter of each descent is $y$ or $z$.
Indeed, spine letters increase. The label of $y$ is $1$, and the
label of $z$ is $a+2$. A spine letter following $z$ must have index
at least $a+1$ and therefore label at least $a+3$. If $c_t$ immediately
precedes $z$, its label is $t+1$ for $t\leq a$ and $t+2$ for $t>a$.
Thus a descent from a spine letter into $z$ occurs exactly when $t>a$.
There are at most two descents.

An extension has two descents exactly in the following cases, parametrized
by $(h,i)\in[1,j-1]\times[a+1,b-1]$:
\begin{itemize}[itemsep=3pt,topsep=4pt]
\item If $h<i$, place $y$ in gap $h$ and $z$ in gap $i$. The descent set is
      $\{h,i+1\}$.
\item If $h>i$, place $z$ in gap $i$ and $y$ in gap $h$. The descent set is
      $\{i,h+1\}$.
\item If $h=i$, place $z$ before $y$ in their common gap. The descent set is
      $\{h,h+1\}$.
\end{itemize}
To check exhaustion, distinct gaps require $s\geq1$ for a descent into $y$
and $t>a$ for a descent into $z$. At a common gap, the order $y,z$ gives
only one descent; the order $z,y$ gives two exactly when $t>a$.
Thus each extension with two descents occurs once in the list. Its descent
set is $\{\min(h,i),\max(h,i)+1\}$, proving \eqref{eq:kernel}.
The diagonal $x_h^2$ encodes two distinct adjacent descents; it is not to be
discarded or counted twice.
\end{proof}

The bound of two descents in fact holds for every natural labeling: deleting
the two foot letters leaves an increasing word. Each maximal decreasing run
of length $r$ requires at least $r-1$ deletions, so two deletions bound the
total number of descents by two. The convenient labeling above is used for
the more specific statement that a descent can only end at a foot.

\begin{proof}[Necessity in Theorem~\ref{thm:classification}, lower case]
Assume $\suppF(K_{\Dpos abj})\subseteq\suppF(K_{\Dpos ABJ})$.
The map from degree-two monomials in Lemma~\ref{lem:kernel} to descent sets
is injective. The monomials involving $x_1$ in \eqref{eq:kernel} are exactly
$x_1x_i$ for $i\in[a+1,b-1]$: $j\geq2$ puts $x_1$ in the first
factor, and $a\geq1$ excludes it from the second. The same reasoning
uses $J\geq2$ and $A\geq1$ in the target. Consequently
\[
 [a+1,b-1]\subseteq[A+1,B-1],
\]
which gives $A\leq a$ and $B\geq b$.

It remains to consider $J<j$. If $J<b$, the source contains
$x_Jx_{b-1}$: its first index lies in $[1,j-1]$ and its second in
$[a+1,b-1]$. Both indices exceed $J-1$, so the target's first factor
$x_1+\cdots+x_{J-1}$ cannot supply either. This contradicts support
containment. Hence $J\geq b$.
Now the source contains $x_{a+1}x_{j-1}$. Its index $j-1$ exceeds $J-1$,
whereas $a+1\leq b-1\leq J-1$. To appear in the target, $j-1$ must belong
to $[A+1,B-1]$, forcing $B\geq j$. This proves
\eqref{eq:lower-criterion} using support alone.
\end{proof}

\section{The endpoint swap}

The additional move exchanges the upper attachment $b$ of $z$ with
the attachment $j$ of $y$, taking $\Dpos abj$ to $\Dpos ajb$.
The exceptional case in its injection is essential: interchanging the feet
in every word would fail to preserve descents when $z$ is in its earliest gap.

\begin{lemma}\label{lem:swap}
If $b<j$, then
\begin{equation}\label{eq:swap}
 K_{\Dpos ajb}-K_{\Dpos abj}
   =\sum_{r=1}^{a}\sum_{s=b+1}^{j}F_{k+2,\{r,s\}}.
\end{equation}
\end{lemma}

\begin{proof}
Write $P=\Dpos abj$ and $R=\Dpos ajb$, and use the common natural labeling
\eqref{eq:label-order}. In $P$ the gaps $(t,s)$ for $(z,y)$ range over
$[a,b-1]\times[0,j-1]$; in $R$ they range over
$[a,j-1]\times[0,b-1]$.
Map identically every extension common to $P$ and $R$. These are exactly the extensions
with $t<b$ and $s<b$, including both orders when the gaps coincide.
Both shared-gap orders are legal in both posets: $a<b<j$ makes the two feet
incomparable on each side.

An extension of $P$ outside this common set has
$a\leq t<b\leq s<j$, so its foot gaps are distinct. Define its image in
$R$ by
\begin{equation}\label{eq:injection}
 (t',s')=
 \begin{cases}
   (s,t),&t>a,\\
   (s,0),&t=a.
 \end{cases}
\end{equation}
For $t>a$, this interchanges the foot gaps. The original and image words
both have descent set $\{t,s+1\}$.
For $t=a$, the original $z$ creates no descent, and the only descent is
at $s+1$. Moving $y$ to the beginning and $z$ to gap $s$ gives the same
singleton descent set $\{s+1\}$.

The nonfixed images have $t'\geq b$, and their $y$-gaps are either $0$ or
in $[a+1,b-1]$. Thus they are distinct from the fixed images, and
\eqref{eq:injection} is injective: $t'$ recovers the old $s$, while $s'$
recovers the old $t$ (with $s'=0$ corresponding to $t=a$).
This proves descent preservation and injectivity on all extensions of $P$.

In the noncommon extensions of $R$, fix the $z$-gap
$v\in[b,j-1]$. The available $y$-gaps are $[0,b-1]$. The injection
covers gap $0$ from the case $t=a$, and gaps $[a+1,b-1]$ from the
cases $t>a$. The unmatched gaps are therefore $u\in[1,a]$.
There is exactly one extension for each such $(u,v)$, with descent set
$\{u,v+1\}$. Summing these terms by \eqref{eq:LE-expansion} gives
\eqref{eq:swap}.
\end{proof}

There is a useful ordinal-sum reduction. For $b<j$, put $m=j-1$ and remove
the common upper chain $c_j<\cdots<c_k$. The bottom posets have spine
$c_1<\cdots<c_m$ and foot intervals respectively
\[
 \{[a,b],[0,m+1]\},\qquad
 \{[a,m+1],[0,b]\}.
\]
Here an endpoint $0$ means no lower spine relation and $m+1$ means no upper
spine relation. Thus the primitive comparison exchanges a two-sided and an
isolated foot for an upper and a lower foot. The same injection proves the
core identity in degree $m+2=j+1$. Appending the common chain sends
$F_{j+1,S}$ to $F_{k+2,S}$, because it adds only increasing largest labels
and no descent. This is the ordinal-sum special case of
\cite[Theorem 5.4]{LM}; it propagates the primitive inequality but does not
prove it. The direct proof above includes that primitive comparison.

\begin{example}\label{ex:small}
Take $k=4$, $a=1$, $b=3$, $j=4$. Then
\begin{equation}\label{eq:small}
 K_{D_4(1,4,3)}-K_{D_4(1,3,4)}=F_{6,\{1,4\}}.
\end{equation}
The label order is $y,c_1,z,c_2,c_3,c_4$.
The exceptional source word $c_1zc_2c_3yc_4$ has descent set $\{4\}$;
its image $yc_1c_2c_3zc_4$ has the same descent set.
The unique unmatched word is $c_1yc_2c_3zc_4$, with descent set
$\{1,4\}$. This accounts directly for \eqref{eq:small}.
\end{example}

\section{Completion of the classification}

\begin{proof}[Sufficiency in Theorem~\ref{thm:classification}, lower case]
Suppose \eqref{eq:lower-criterion} holds. If $J\geq j$, every generating
relation of $Q=\Dpos ABJ$ is already a relation of $P=\Dpos abj$:
$c_A\leq c_a<z<c_b\leq c_B$ and $y<c_j\leq c_J$.
Thus $Q$ has weaker relations on the same vertices. A natural labeling of
$P$ is also natural for $Q$, and $\LE(P)\subseteq\LE(Q)$, so
\eqref{eq:LE-expansion} gives $P\leq_F Q$. This is the usual
relation-deletion argument; see \cite[Section 4]{LM}.

If $J<j$, the second alternative gives $J\geq b$ and $B\geq j$.
In particular $b<j$, so Lemma~\ref{lem:swap} gives
\[
 \Dpos abj\leq_F\Dpos ajb.
\]
Apply relation deletion from $\Dpos ajb$ to $Q$, using
$A\leq a$, $B\geq j$ and $J\geq b$. The resulting two positive
differences sum to $K_Q-K_P$.
Finally, coefficientwise fundamental positivity always implies fundamental
support containment, so the necessity proved above completes all three
equivalences in the lower case.
\end{proof}

\begin{proof}[Upper and cross cases in Theorem~\ref{thm:classification}]
Order duality, followed by reversing the spine indices, sends
\[
 \Upos abj\quad\hbox{to}\quad
 D_k(k+1-b,k+1-a,k+1-j).
\]
Duality sends a fundamental descent set $S$ to
$\{n-d:d\in S\}$, preserving coefficientwise comparison and support
containment; see \cite[Lemma 2.7]{LM}. Substituting the displayed parameters
in \eqref{eq:lower-criterion} gives precisely
\eqref{eq:upper-criterion}.

For cross comparisons, every lower-foot member has a two-descent term
whose descent set contains $1$, by Lemma~\ref{lem:kernel} and the
nonempty interval $[a+1,b-1]$.
Every extension of a lower-foot member ends at $c_k$, its unique maximum,
which has the largest natural label in \eqref{eq:label-order}.
Thus no fundamental support set contains $n-1$.
By duality, every upper-foot member has a support set containing $n-1$
and no support set containing $1$. Neither cross-direction support
containment can hold. This also rules out both cross-direction positive
comparisons.
\end{proof}

The argument applies to any admissible displayed spine, without assuming
that it is unique. If two admissible lower triples represent isomorphic
posets, apply Theorem~\ref{thm:classification} in both directions: the first
two inequalities force $A=a$ and $B=b$, and the disjunction then forces
$J=j$. The upper case is dual, and cross types are already distinguished.
Thus alternate admissible spines do not create an ambiguity in this endpoint
criterion. No general reconstruction result is asserted here.

\begin{proposition}\label{prop:nondeletion}
For every admissible $b<j$, the two posets in Lemma~\ref{lem:swap} cannot be
obtained from each other by relation deletion under any vertex bijection.
Equivalently, their linear-extension sets have no containment in either
direction under any choices of natural labelings.
\end{proposition}

\begin{proof}
Both posets have the same number of strict comparable pairs, namely
\begin{equation}\label{eq:pairs}
 \binom{k}{2}+a+(k-b+1)+(k-j+1).
\end{equation}
Here the four terms count spine pairs, predecessors of $z$, successors of
$z$, and successors of $y$; the feet are incomparable because $b<j$.
Any order-preserving bijection between posets with equal numbers of
comparable pairs must send their entire relation sets onto each other,
and hence be an isomorphism.

Both posets have exactly the two minimal elements $c_1,y$. The numbers
of elements strictly above those minima are respectively
\[
 \{k,k-j+1\}\quad\hbox{and}\quad\{k,k-b+1\}.
\]
These multisets differ when $b<j$, so the posets are not isomorphic.
There is therefore no order-preserving bijection in either direction, as
required.
The equivalent formulation follows because the intersection of all linear
extensions recovers a poset's order; containment of extension sets would
give the reverse containment of the transported order relations
\cite[Theorem 4.2]{LM}.
\end{proof}

In Example~\ref{ex:small}, the all-strict and dual all-strict jump
sequences coincide for the two posets. The positive
direction in \eqref{eq:small} therefore supplies information beyond these
known jump marginals. Proposition~\ref{prop:nondeletion} distinguishes the
swap from relation deletion; it does not claim non-derivability from every
combination of published positivity techniques.

\section{A window-count conjecture}

Fix $k\geq3$ and a nonnegative integer $\ell$. A displayed spine poset has
chain $c_1<\cdots<c_k$ and $\ell$ distinct feet $e_i$, specified by a
multiset of intervals $[l_i,h_i]$ with
\[
 0\leq l_i<h_i\leq k+1,\qquad h_i-l_i\geq2.
\]
Its generators are $c_{l_i}<e_i$ when $l_i>0$, and $e_i<c_{h_i}$ when
$h_i\leq k$, together with the spine order. All relations are weak and all
others are transitive consequences. Repeated intervals specify distinct
feet. The interval $[0,k+1]$ gives an isolated foot. The displayed spine
is longest: any chain foot can be replaced by a spine position strictly
inside its interval; comparable feet have ordered disjoint interiors, so
these replacements are distinct and preserve order.

For two such objects $P,Q$ with the \emph{same $k$ and the same $\ell$},
write $W(P,Q)$ if for every integer window $0\leq p\leq q\leq k+1$,
\begin{equation}\label{eq:window}
 \#\{i:p\leq l_i(Q),\ h_i(Q)\leq q\}
 \ \leq\
 \#\{i:p\leq l_i(P),\ h_i(P)\leq q\}.
\end{equation}
In words, $Q$ has no more foot intervals inside any window than $P$.

\begin{conjecture}\label{conj:window}
For displayed spine posets at a common spine length and equal foot count,
$W(P,Q)$ is equivalent both to $P\leq_F Q$ and to
$\suppF(K_P)\subseteq\suppF(K_Q)$.
\end{conjecture}

This formulation arose from computational exploration supplied with the
adversarial AI review of Revision 1. The reported evidence covers
$4\,857\,097$ ordered pairs of interval-multiset representations: two feet
with $3\leq k\leq8$, three with $3\leq k\leq6$, and four with
$3\leq k\leq4$, with no disagreement between the three predicates.
These are representation counts, not an isomorphism-quotiented census, and
are evidence for the conjecture, not a proof. The programs, received outputs and replay coverage for this conjecture
experiment are archived with Version~1~\cite{Prior}. No claim
about comparisons between different spine lengths is included, and no
priority claim is made for the underlying interval-count order itself.

The two-foot lower case reduces exactly to Theorem~\ref{thm:classification}.
Its interval multisets are $\{[a,b],[0,j]\}$ and
$\{[A,B],[0,J]\}$. Windows with $p\geq1$ compare only the two-sided feet;
their inequalities are equivalent to $[a,b]\subseteq[A,B]$, by taking the
window $[A,B]$ for necessity. Prefix windows $[0,q]$ compare the cumulative
counts of upper endpoints $b,j$ and $B,J$. The source count is at least the target count at every threshold $q$ precisely when the first and second sorted source endpoints are each at most the corresponding target endpoint: the count reaches each rank at that endpoint. These are the inequalities in \eqref{eq:sorted}. Together these recover \eqref{eq:lower-criterion}.
Reflection gives the upper case. For opposite orientations,
$W(D,U)$ fails on $[1,k+1]$ and $W(U,D)$ fails on $[0,k]$, since the
target has two foot intervals there and the source has only one.

For one-sided or isolated feet only, proper interior windows contain none
of their intervals. Prefix and suffix windows compare respectively the
sorted upper and lower endpoints. Each interval has lower endpoint $0$
or upper endpoint $k+1$. Sorting first by the lower endpoint and then by
the upper endpoint therefore puts both endpoint lists in nondecreasing
order. These inequalities are
equivalent to containment of each source interval in its corresponding
target interval. Thus this specialization is the corrected caterpillar
criterion of \cite[Theorem 6.2]{LM}, with the correction in \cite{LMcorrection}. The general case with two-sided feet
lies outside the proof given here. A subsequent preprint proposes a general
proof and records its result as a candidate theorem~\cite{Window}.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The classification concerns one two-sided foot and one lower or upper foot,
with the exact domains \eqref{eq:lower-def} and their stated upper analogues,
at a common $k$. It does not cover multiple two-sided feet, arbitrary
additional feet, isolated second feet, or mixed strict and weak labels.
Conjecture~\ref{conj:window} concerns a larger all-weak family at fixed spine
length and foot count. The finite exploration in Section~5 concerns that
broader statement. Its status here is conjectural.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version~2.6, editorial edition~2
\cite{AIMR}, as the research and verification protocol.
Theorem~\ref{thm:classification}, Lemmas~\ref{lem:kernel} and~\ref{lem:swap}, Example~\ref{ex:small} and
Proposition~\ref{prop:nondeletion} meet the established-result criterion
through a kernel-checked formal proof of each stated claim.
The accompanying Verification and Reproducibility Report points to
\nolinkurl{CLAIM_MAP.md}, which maps the published hypotheses and
conclusions to their Lean statements.
The formalization defines Conjecture~\ref{conj:window} as a proposition and
uses it in none of the proofs.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex agents contributed discovery, proof development, diagnostics
and exposition. GPT produced the Lean formalization. In a separate OpenAI session, Codex rebuilt the project and compared its statements with the paper. Claude (Anthropic)
reviewed the proofs of Revision~1 and supplied the window formulation and
its exploratory computations. GPT and Claude subsequently examined the
Version~2 proof correspondence and ran separate bounded checks.
The support report identifies the reviewed editions, model versions where
known, and the scope and provenance of the Linux checks.
The author directed the work and retains
responsibility for corrections and release. No human mathematical
examination is recorded.

\paragraph{Tools and computational resources.}
Lean~4.19.0 checked the project against pinned mathlib dependencies. The
generating functions are represented on every finite alphabet: each monomial
appears on some finite initial alphabet. The proof establishes uniqueness
of their fundamental coordinates. Independent finite diagnostics enumerated
linear extensions from the generating relations and checked all $45\,044$
ordered comparisons for $3\leq k\leq7$.

\paragraph{Reproducibility and supporting material.}
The accompanying archive \nolinkurl{PPARTITION_TWO_FOOT_SUPPORT_V2.zip}
contains the manuscript source, formal proofs, dependency lock, claim map,
and \emph{Verification and Reproducibility Report}
(\nolinkurl{VERIFICATION_REPORT.md}). Its \nolinkurl{README.md} gives
the commands for rebuilding the proofs and checking their axiom dependencies.
The Lean source is in the archive’s \nolinkurl{lean/} directory. Within it,
\nolinkurl{TwoFoot/PaperStatement.lean} gives the statement and proof of Theorem~\ref{thm:classification} under the name \nolinkurl{theorem1_actual}.
The bounded two-foot check is included as \nolinkurl{evidence/check_small.py}.
The historical diagnostics and earlier assurance record are preserved with
Version~1~\cite{Prior}.

\paragraph{Reuse and declarations.}
Original text and code are offered under CC0~1.0 Universal; cited and other
third-party material retains its own rights.

\paragraph{Corrections.}
Send mathematical or exposition
reports identifying this version and the affected statement through
\url{https://tally.so/r/XxVr7O}. The author is responsible for investigating
reports, preserving released editions and linking substantive corrections to
the affected version, under the process in the accompanying assurance record.

\end{document}